\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,booktabs}
\usepackage[margin=1in,includefoot,footskip=23pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Binary periodic Golay pairs of lengths 106 and 130},pdfauthor={Artem Germanov}}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\begin{document}
\begin{center}
{\LARGE\bfseries Binary periodic Golay pairs of lengths 106 and 130\par}
\medskip Artem Germanov\\[2pt] 25 November 2026
\end{center}
\begin{abstract}
A periodic Golay pair consists of two sign sequences whose correlations with
their own cyclic shifts cancel at every nonzero shift. We give one such pair
of length 106 and two inequivalent pairs of length 130. We found the pairs by
constructing the second sequence from the first. At length 106, recording
whether each sign agrees with the one 53 positions away allowed us to discard
whole families of sequences at once. At length 130 we split the first sequence
into even and odd positions and matched halves whose contributions cancel at every even shift.
\end{abstract}

\section{The existence question}
Place a row of signs on a circle and compare it with a copy rotated by one or
more positions. Its score is the number of agreements minus the number of
disagreements. Two rows form a periodic Golay pair if their scores add to zero
at every nonzero rotation. For example, at length two, rotating \((+,+)\) by
one position gives two agreements, while rotating \((+,-)\) gives two
disagreements. Thus the scores are \(2\) and \(-2\) at the only shift to check.

Which lengths admit such a pair? \DJ okovi\'c and Kotsireas listed 106 and 130
among the open cases in 2015 \cite[\S5]{dk}. Lumsden, Kotsireas and Bright
subsequently found pairs at length 90 using compression \cite[\S7.1]{lkb}.
We establish existence at 106 and 130 by exhibiting the signs in
Section~\ref{sec:pairs}. We search restricted families in which the first row
determines the second. A single successful choice then settles existence at
that length.

\heading{Searching one row.}
For a row \(A\) of even length \(n\), write its score at shift \(s\) as
\(C_A(s)=\sum_{i=0}^{n-1} A_i A_{i+s}\), with indices taken modulo the row
length throughout. We use two standard operations on sign sequences,
decimation and alternating negation \cite[\S2.1]{lkb}. Choose \(k\) coprime
to \(n\), read \(A\) in steps of \(k\) starting at index zero, and flip the
signs at odd indices of the resulting row. We require \(B\) to be that row.
We checked this relation in two earlier examples. It holds for Golay's length-10
pair with \(k=7\) after replacing \(A_j\) by \(-A_{j+1}\) \cite{golay},
and directly for the published length-122 pair with \(k=111\) \cite[\S3.3]{dk}.

Each fixed \(k\) leaves \(n\) signs to choose. The test on those signs follows
by reindexing the sum for \(C_B\). Each product in it acquires the sign
\((-1)^s\), and its two indices in \(A\) are \(ks\) apart. Thus
\begin{equation}
 B_i=(-1)^i A_{ki},\qquad C_A(s)+(-1)^s C_A(ks)=0\quad(1\le s<n).
 \label{eq:one}
\end{equation}
\begin{center}
\begin{tabular}{rll}
\toprule
Length & All ordered pairs \((A,B)\) & Candidates for one fixed \(k\)\\
\midrule
106 & \(2^{212}\approx 6.582\times10^{63}\) & \(2^{106}\approx 8.113\times10^{31}\)\\
130 & \(2^{260}\approx 1.853\times10^{78}\) & \(2^{130}\approx 1.361\times10^{39}\)\\
\bottomrule
\end{tabular}
\end{center}

There is also a useful check on the row sums. Summing \(C_A(s)\) over all
shifts counts every product \(A_iA_j\) once, giving \((\sum_i A_i)^2\).
For a complementary pair only the zero shift contributes to the combined
sum. Hence \((\sum_i A_i)^2+(\sum_i B_i)^2=2n\). Since \(k\) is odd,
the sum of \(B\) is the alternating sum \(\sum_i(-1)^i A_i\).

\newpage
\section{Finding a pair at length 106}
At an even shift \(s\), equation~\eqref{eq:one} requires the scores at \(s\)
and \(ks\) to have opposite signs and equal magnitude. We chose \(k\) so that
applying the same rule a second time returns to a score we already know.
A shift and its reverse have the same score, so \(k^2\equiv-1\pmod{106}\)
does this. The two choices are 23 and \(83\equiv-23\). They give reversals
of the same second row, so we used 23. For the first row printed in
Section~\ref{sec:pairs}, the successive shifts \(2,46,104\) have scores
\(-2,+2,-2\), and \(104\equiv-2\).

Even with \(k\) fixed there are \(2^{106}\) rows. Pair positions halfway around
the circle, \(i\) and \(i+53\). Knowing whether the two signs agree still
leaves a choice of their first sign, but determines the second once that
choice is made. We record the agreements in a 53-bit mask \(M\), with a
one for agreement. Each mask thus stands for \(2^{53}\) rows. We first ask
whether a mask can be ruled out before choosing any of those signs.

\heading{What the mask reveals.}
Each residue \(j\) modulo 53 occurs once at an even position and once at an odd
position. Call their entries \(E_j,O_j\), and set \(U_j=(E_j+O_j)/2\) and
\(V_j=(E_j-O_j)/2\). At an agreement, \(U_j\) holds the shared sign and
\(V_j=0\). At a disagreement, \(V_j\) holds the even-position sign and
\(U_j=0\). For a shift \(s\), let \(d\) be its residue modulo 53.
An even shift compares positions of the same parity and an odd shift
interchanges them, giving \(C_A(s)=2(C_U(d)+(-1)^s C_V(d))\).
Each nonzero \(d\) occurs at one even and one odd shift. Adding their equations
in~\eqref{eq:one} leaves \(C_U(d)+C_V(kd)=0\). Subtracting them gives the
same condition at \(kd\), since \(k^2d\equiv-d\). It suffices to test
\(1\le d\le26\), as reverse shifts give the same scores and shift 53 cancels automatically.

Write \(H(d)\) for the number of positions where \(M\) and its rotation by
\(d\) both have a one. The first correlation has \(H(d)\) nonzero products.
The second counts products at two zero-bits, giving \(53-2|M|+H(kd)\)
nonzero products, where \(|M|\) counts the ones. Each product is \(+1\) or
\(-1\). An odd number cannot cancel, so \(H(d)\) and \(H(kd)\) must have
opposite parity. One failed shift rules out all \(2^{53}\) rows for that mask.

We chose the row sums \(4,14\), since \(4^2+14^2=212\). Then
\(\sum_j U_j=2\) and \(\sum_j V_j=7\). In particular, \(U\) has an even
number of nonzero signs, so the mask has an even number of ones. Up to reversing a shift,
multiplication by 23 pairs the 26 distances into 13 pairs. The test prescribes
one odd overlap in each pair. We generated masks from the \(2^{13}\) allowed
overlap patterns using a finite-field norm.\footnote{Encode the mask as
\(m(x)=\sum_{M_j=1}x^j\) with binary coefficients modulo \(x^{53}-1\).
The coefficient of \(x^d\) in \(m(x)m(x^{-1})\) is \(H(d)\bmod 2\).
The even-weight polynomials form a field of order \(2^{52}\), since 2 has
order 52 modulo 53. Inversion of \(x\) raises \(m\) to the power \(2^{26}\).
The product is therefore the norm to the subfield of order \(2^{26}\);
each of the \(2^{13}\) allowed nonzero values has \(2^{26}+1\) preimages.}
Of the \(2^{52}\) even-weight masks, 549,755,822,080 pass. Identifying masks
related by rotation or multiplication of indices by a nonzero residue leaves
199,476,148 classes. The discovery run examined 1,383,645 classes
(0.694\%) through the batch containing the reported pair.

\heading{Choosing the signs.}
At each shift, exactly half the nonzero products must be negative. A product is
negative when its two sign bits differ. Modulo two this is the sum of the bits,
so the required parity of the negative count gives a linear equation. For the
mask of the reported pair the 26 shift equations are independent. The
parities of the numbers of minus signs required to give the totals \(2,7\)
supply one further independent equation. This leaves \(53-27=26\) free bits. In a CPU
replay of this mask we tried all \(2^{26}=67{,}108{,}864\) assignments.
Of these, 2,718,830 had the required sums and one passed every shift.

\newpage
\section{Matching the even and odd positions at length 130}
At length 130, \(k^2\equiv-1\pmod{130}\) gives two choices up to sign,
47 and 57. Here we can organize the search around a shorter sequence. Write
the 130 entries of \(A\) in 13 rows of ten, and let \(T_r\) be the sum
of column \(r\), for \(0\le r<10\). These ten sums are a \emph{compression}
of \(A\) \cite{compression}. Knowing them lets us test a necessary condition
on a whole family of length-130 rows before expanding any of them.

Indeed, the correlation \(C_T(d)\) collects all products from \(A\) whose
index difference is \(d\) modulo ten. The compressed second row has entries
\((-1)^rT_{kr\bmod 10}\). Consequently the two compressed rows must have
canceling correlations at every nonzero shift modulo ten. At zero their
combined score must be 260, the sum of the full scores over all shifts
divisible by ten. Their squared norms are equal, so \(\sum_r T_r^2=130\).

Each column sum is odd because it adds 13 signs. For \(2n=260\) the possible absolute
totals, up to order, are \((2,16)\) and \((8,14)\). We used these
positive, ordered choices. Among the 211,200 ten-column patterns with these
totals and squared norm 130, 7,120 pass the compressed correlation test.
Even cyclic shifts and multiplication of indices by units modulo ten
reduce them to 356 representative patterns.

\heading{Expanding a column.}
To make expansion feasible we imposed the additional symmetry
\(A_i=A_{61i\bmod130}\). Multiplying an index by 61 leaves its column
unchanged, and doing so three times returns to the starting index. In each
column the 13 indices form one fixed point and four triples, so only five
signs can be chosen independently. For example, column 8 of the first
length-130 solution sums to seven. It needs ten plus signs, which ordinarily
allows \(\binom{13}{10}=286\) placements. With the symmetry, the fixed point
and three of the four triples must be positive. This leaves just four
placements. Only 29 of the 356 patterns can be expanded with this symmetry.

\heading{Matching two halves of a row.}
An even shift compares even-indexed entries only with even-indexed entries,
and likewise for the odd ones. Write \(E_j=A_{2j}\) and \(O_j=A_{2j+1}\),
two rows of length 65. For a half \(X\), record the vector whose entry at
\(t\ne0\) is \(C_X(t)+C_X(kt)\). The full score in~\eqref{eq:one} at
\(s=2t\) is the sum of the corresponding entries for \(E\) and \(O\).
Hence two halves pass every even shift exactly when their vectors are
negatives of each other. Related searches have matched rows by their
difference counts \cite[\S4]{dk}.

For each column pattern and \(k\), we stored the possible even halves in a
hash table keyed by their vectors. Each odd half then needed one lookup
to find all its partners. The search made 207,648 insertions and 225,216
lookups across both multipliers. Odd shifts compare entries across halves,
so the CPU tested those shifts on each retrieved combination. The counts
below include both choices of \(k\).
\begin{center}
\begin{tabular}{lr}
\toprule
Stage & Choices of row and multiplier\\
\midrule
Before imposing the column symmetry & \(2\cdot 2^{130}=2^{131}\)\\
After imposing the column symmetry & \(2\cdot 2^{50}=2^{51}\)\\
Combinations of halves in the 29 patterns & 736,791,552\\
Pairs of halves retrieved by matching at even shifts & 189,820\\
Assignments also passing the odd shifts & 8\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\section{The pairs}\label{sec:pairs}
Read each bracket from left to right, one line at a time. The symbols \(+\)
and \(-\) denote \(+1\) and \(-1\), following \cite[\S7.1]{lkb}.
Substitution in the defining sum gives \(C_A(s)+C_B(s)=0\) at all 105
nonzero shifts for the first pair and all 129 for each of the other two.

\heading{Length 106, \(k=23\).}
{\small\renewcommand{\arraystretch}{0.98}
\[
A_{1}=\left[\begin{array}{@{\,}*{22}{c@{}}@{\,}}
+&-&-&+&+&-&+&+&-&-&-&-&+&-&-&+&-&+&-&-&-&+ \\
-&+&+&+&+&-&+&+&+&+&-&+&+&-&+&+&+&+&+&+&-&- \\
+&-&+&+&+&-&+&+&-&-&+&-&-&-&+&+&-&-&-&-&-&+ \\
+&+&-&+&+&+&+&-&+&-&+&-&+&-&+&-&-&-&-&+&+&- \\
-&+&+&-&-&-&+&+&+&+&-&-&+&-&+&-&-&-
\end{array}\right]\quad B_{1}=\left[\begin{array}{@{\,}*{22}{c@{}}@{\,}}
+&-&+&-&-&+&-&+&+&+&-&-&-&+&+&+&+&+&+&+&+&- \\
-&+&-&+&-&+&-&-&+&+&+&-&+&+&+&-&+&+&+&-&+&+ \\
+&+&-&-&+&-&+&-&+&+&+&+&-&-&-&-&-&-&+&-&+&+ \\
+&+&+&+&-&+&+&-&+&-&-&+&-&-&+&+&-&+&+&-&+&+ \\
-&-&-&+&+&+&-&-&-&+&+&-&+&-&-&-&-&+
\end{array}\right]
\]
}
\heading{Length 130, \(k=57\).}
{\small\renewcommand{\arraystretch}{0.98}
\[
A_{2}=\left[\begin{array}{@{\,}*{22}{c@{}}@{\,}}
-&+&+&+&+&+&+&-&+&-&-&-&-&+&+&+&+&-&+&-&-&- \\
+&+&-&-&-&+&+&-&-&-&+&-&-&-&-&-&+&+&+&-&+&+ \\
-&+&-&-&-&+&-&-&-&+&-&-&-&+&+&-&-&+&-&-&+&+ \\
+&+&-&+&+&-&+&-&+&-&-&-&+&-&+&+&-&-&-&+&-&+ \\
+&-&-&+&+&-&+&-&+&+&+&-&+&-&+&+&-&-&+&+&+&- \\
+&-&+&+&+&+&-&+&-&-&+&-&+&-&-&+&+&-&+&+
\end{array}\right]\quad B_{2}=\left[\begin{array}{@{\,}*{22}{c@{}}@{\,}}
-&-&+&+&+&+&-&+&+&+&-&-&-&-&+&+&+&+&-&-&+&- \\
-&+&-&-&-&+&-&+&-&+&+&-&-&-&+&+&-&-&+&+&-&+ \\
+&+&+&+&+&+&+&+&-&+&+&-&+&-&-&-&+&-&-&-&+&- \\
+&-&+&+&-&+&+&-&+&-&+&+&-&+&-&-&-&+&+&+&+&+ \\
-&-&-&-&-&+&+&-&-&-&+&-&+&+&+&+&+&-&-&+&-&- \\
-&-&+&+&+&+&+&-&+&-&+&+&+&+&-&+&+&+&+&+
\end{array}\right]
\]
}
\heading{Length 130, \(k=47\).}
{\small\renewcommand{\arraystretch}{0.98}
\[
A_{3}=\left[\begin{array}{@{\,}*{22}{c@{}}@{\,}}
-&+&-&+&-&+&-&+&-&+&+&-&+&+&+&+&+&-&+&-&-&- \\
+&-&+&-&-&-&+&+&+&-&-&-&+&-&+&+&-&-&+&-&+&- \\
+&+&+&+&+&+&-&-&+&+&+&-&+&+&+&+&-&+&+&-&-&+ \\
+&+&+&+&-&-&-&-&+&-&+&-&+&+&-&+&+&-&+&+&+&- \\
-&+&+&+&+&-&+&-&-&+&-&+&+&-&-&-&-&-&-&-&-&- \\
-&-&-&+&-&+&+&+&+&-&+&-&-&-&+&+&+&-&-&+
\end{array}\right]\quad B_{3}=\left[\begin{array}{@{\,}*{22}{c@{}}@{\,}}
-&-&+&+&+&+&+&-&+&+&-&+&+&-&-&+&-&+&+&-&+&+ \\
+&+&-&-&+&-&+&+&-&+&+&+&-&-&-&-&-&-&-&+&+&+ \\
+&+&+&-&+&+&+&-&-&+&+&-&-&-&+&+&+&-&+&+&+&- \\
-&-&+&+&+&+&-&+&-&-&+&+&-&+&+&-&+&-&+&+&+&- \\
-&+&-&-&+&-&-&-&+&-&+&+&-&-&-&+&+&-&+&-&-&- \\
+&+&-&+&+&+&-&+&+&-&-&-&+&-&-&+&-&+&+&+
\end{array}\right]
\]
}
\heading{Why the length-130 pairs are inequivalent.}
Of the eight assignments, four give the second pair up to a common
multiplication of indices and four give the third. To distinguish these
groups, take the absolute values of the ordinary and alternating sums of
each row. The two multisets are \(\{2,2,16,16\}\) and \(\{8,8,14,14\}\).
Shifts, reversals, sign changes of a row and common multiplications of indices
preserve the magnitudes. Swapping the rows or negating alternate entries of
both rows permutes the four values \cite[\S2.1]{lkb}. Thus no composition
of these equivalences carries one pair to the other.
\end{document}